\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Gal}{\mathrm{Gal}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\ddd}{\mathrm{dR}}
\newcommand{\Adele}{\mathbb A}
\newcommand{\HH}{\mathcal H}
\newcommand{\nuu}{\mathcal N}
\newcommand{\atc}{\texttt{galoisReciprocity}}
\newcommand{\ATCref}{\cite{ATC}}
\begin{document}
\title[Fields of Frobenius coefficients]{Fields of Frobenius coefficients from separable spectra with varying exceptional sets}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}
\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Fields of Frobenius coefficients from separable spectra with varying exceptional sets}}
\date{1 January 2027}
\subjclass[2020]{Primary 11F80, 11F70; Secondary 11S25, 22D10}
\keywords{Frobenius polynomials, field of rationality, separability, spherical Hecke operators, de Rham representations}
\begin{abstract}
We prove a field-of-values criterion for arrays whose conjugates are
realised in a countable family up to one imaginary norm twist and
exceptional sets depending on the conjugation. The exceptional sets
may have density zero. Outside a single exceptional set all entries
belong to one number field, without an algebraicity assumption.
We apply the criterion to irreducible subrepresentations of one
separable unitary representation. Using the external arithmetic tensor
curve reciprocity theorem we deduce a common field for all coefficients
at all good places of an absolutely irreducible geometric representation.
We detail the passage from the definitions in its formal statement
to the classical argument.
\end{abstract}
\maketitle
\tableofcontents

\section{The criterion and its arithmetic application}
A fixed unitary action on a separable Hilbert space contains at most
countably many inequivalent closed irreducible subrepresentations. Two issues prevent an
immediate conclusion about arithmetic coefficients. A spectral
realisation may require a different imaginary twist for each
comparison isomorphism, and the places on which the comparison holds
may vary. We address both issues simultaneously.

\subsection{Varying exceptional sets}
Write $\Qbar$ for the algebraic numbers in $\CC$. For a prime
$\ell$, let $\Qlbar$ be an algebraic closure of $\Ql$.
All isomorphisms from $\Qlbar$ to $\CC$ below are field
isomorphisms, with no continuity requirement.
Let $I$ be a countably infinite set, let $q_v>1$ be an integer
for each $v\in I$, and let $(\mu_n)_{n\ge1}$ be a sequence of
probability measures on the power set of $I$. Define
\[
 \nuu=\{D\subseteq I:\lim_{n\to\infty}\mu_n(D)=0\}.
\]
It is a proper ideal of subsets, closed under passing to subsets
and taking finite unions. For point masses along an enumeration
without repetition this is the ideal of finite sets. Uniform measures
on initial segments give the ideal of sets of natural density zero.
We also allow $\nuu=\{\varnothing\}$ by taking a constant measure
with positive mass at every point.

\begin{maintheorem}[Descent of arrays]\label{main}
Fix $d\ge1$ and complex entries $c_{v,r}$, $v\in I$, $1\le r\le d$,
with $c_{v,d}\ne0$. Suppose there is a countable family of arrays
$L=(L_{v,r})$ such that for every $\sigma\in\aut(\CC/\QQ)$ there
are an array $L$ in the family, $t\in\RR$ and $D\in\nuu$ with
\begin{equation}\label{eq:match}
 \sigma(c_{v,r})=q_v^{irt}L_{v,r}
 \quad(v\notin D,\ 1\le r\le d).
\end{equation}
Here $i=\sqrt{-1}$, $\aut(\CC/\QQ)$ denotes the field automorphisms fixing $\QQ$, and the powers use the real logarithm of $q_v$.
Then there exist $D_0\in\nuu$ and a single number field $K\subset\CC$
such that
\[
 \boxed{\quad c_{v,r}\in K\qquad(v\notin D_0,\ 1\le r\le d).\quad}
\]
\end{maintheorem}

The scalar $t$ and the set $D$ in \eqref{eq:match} may depend
arbitrarily on $\sigma$. No measurability of these choices is
assumed. The countable family is fixed. In particular any additional
countable set of normalisations can be absorbed into the family.

\subsection{A field for entire good Euler factors}
Let $F$ be a number field, $G_F=\Gal(\overline F/F)$, $\ell$ a
rational prime, $E/\Ql$ finite and $V$ an absolutely irreducible
continuous $E$-linear representation of $G_F$ of dimension $d\ge1$.
Assume finite ramification and the de Rham property at each place
above $\ell$, taken on the underlying $\Ql$-representation. Call a
finite place $v$ good if $v\nmid\ell$ and $V$ is unramified at $v$.
Use geometric Frobenius $F_v^{\rm geom}$ and residue cardinality $q_v$.
Write
\[
 \det(1-T F_v^{\rm geom}\mid V)=1+\sum_{r=1}^d(-1)^r c_{v,r}T^r.
\]

\begin{maintheorem}[Application of external reciprocity]\label{field}
Use the conclusion of \atc\ in \ATCref. Under the stated hypotheses
the field $\QQ(c_{v,r}:v\ {\rm good},\ 1\le r\le d)\subset E$ is a
number field. In particular it contains every projective trace
\begin{equation}\label{eq:z}
                 z_v(V)=\frac{c_{v,1}^d}{c_{v,d}}.
\end{equation}
With only the existence direction of the cofinite matching clause
and the same structural data, the assertion holds after deletion
of a finite set of good places. If all $c_{v,r}$ are already
algebraic over $\QQ$, that cofinite clause suffices for the full
assertion.
\end{maintheorem}

For a summand of a rational system, selecting roots of the ambient
polynomial gives algebraicity wherever that polynomial is defined
and rational. A place good for the summand may be bad for the ambient
system. At such a place this argument gives no algebraicity.
One must either supply it separately or use the all-good-places
clause below.
Even if only the $z_v(V)$ are known to be algebraic, the cofinite
conclusion for these ratios extends to every good place by adjoining
finitely many algebraic numbers.

The companion theorem of \cite[lines 350--379]{ATCVI} gives stronger
arithmetic conclusions, including local models over one Galois CM field
under its hypotheses. Our purpose here is to isolate the weaker
spectral input sufficient for descent, including the case of moving
density-zero exceptions. We do not use the companion theorem.
The verification report \cite{Verify} concerns the external formal
challenge. The interpretation in \cref{sec:bridge} and the deduction
of \cref{field} are ordinary mathematical proofs.

\subsection*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,nd/.style={draw=black!65,rounded corners=2pt,align=center,inner sep=4pt,text width=40mm,minimum height=11mm},edge/.style={-{Stealth[length=4pt]},black!70}]
\node[nd] (a) at (0,0) {Conjugation and\\countable moduli};
\node[nd] (b) at (5,0) {Galois averaging\\over exceptional sets};
\node[nd,fill=black!4] (c) at (10,0) {Array descent\\\cref{main}};
\node[nd,draw=citeblue,dashed] (d) at (0,-1.65) {External reciprocity\\\ATCref};
\node[nd] (e) at (5,-1.65) {Countable spectra\\\cref{sec:hecke,sec:bridge}};
\node[nd,fill=black!4] (f) at (10,-1.65) {Field of coefficients\\\cref{field}};
\draw[edge](a)--(b);\draw[edge](b)--(c);\draw[edge](d)--(e);\draw[edge](e)--(f);\draw[edge](c)--(f);
\end{tikzpicture}
\end{center}

\section{Descent with moving exceptional sets}\label{sec:arrays}
First we force algebraicity using a single conjugation. This step
cannot be replaced by taking the union of all the exceptional sets.

\begin{lemma}\label{generic}
Given countable subsets $S\subset\CC$ and $M\subset\RR$, there
is a field automorphism $\sigma$ of $\CC$ such that
$|\sigma(x)|\notin M$ for every transcendental $x\in S$.
\end{lemma}
\begin{proof}
Let $k$ be the algebraic closure of $\QQ(M)$ in $\CC$, a countable
algebraically closed field stable under complex conjugation.
Take a transcendence basis $(u_j)$ of $\QQ(S)$ over $\QQ$.
Choose real $a_j,b_j$ jointly algebraically independent over $k$,
possible recursively since the index set is countable.
Put $w_j=a_j+i b_j$. The two families $(w_j),(\bar w_j)$ together
are algebraically independent over $k$ by the invertible linear
change of coordinates. The map $u_j\mapsto w_j$ extends to an
automorphism $\sigma$ of $\CC$ by extending both families to
transcendence bases of $\CC/\QQ$ and then passing to algebraic
closures. Both complementary bases have cardinality $|\CC|$.

The relative algebraic closures of $k(w_j:j)$ and $k(\bar w_j:j)$
in $\CC$ intersect in $k$. Indeed any element in the intersection
is algebraic over each of two finite disjoint subfamilies, say of
sizes $m,n$. If it were transcendental over $k$, the transcendence
degree of their union over the field obtained by adjoining this
element to $k$ would be at most $(m-1)+(n-1)$, whereas it is
$m+n-1$. For transcendental $x\in S$, $\sigma(x)$ is algebraic
over $\QQ(w_j:j)$. In fact $\sigma(x)$ is transcendental over $k$.
Otherwise it would belong to $k$. Take a finite subfamily $W$
of the $w_j$ such that $\sigma(x)$ is algebraic over $\QQ(W)$.
The field $\QQ(W,\sigma(x))$ would have transcendence degree $|W|$
over $\QQ$, but also $1+|W|$, since $\sigma(x)$ is transcendental
over $\QQ$ and $W$ is independent over $k$.
The conjugate $\overline{\sigma(x)}$ is algebraic over $k(\bar w_j:j)$.
If $|\sigma(x)|\in M$, then $\sigma(x)=|\sigma(x)|^2/
\overline{\sigma(x)}$ lies in the intersection, a contradiction.
\end{proof}

\begin{lemma}\label{compact}
Let $(x_v)_{v\in I}$ be tuples of a fixed finite length of algebraic
numbers in $\CC$. Identify arrays whose disagreement set belongs
to $\nuu$. If the Galois orbit of the array has countable image
in this quotient, then outside one set in $\nuu$ all entries
belong to a single number field.
\end{lemma}
\begin{proof}
In $G=\Gal(\Qbar/\QQ)$ let $H$ stabilise the equivalence class.
For $g\in G$ put $D_g=\{v:g x_v\ne x_v\}$. Each condition
$g x_v\ne x_v$ is clopen, so $g\mapsto\mu_n(D_g)$ is a uniformly
convergent sum of continuous functions for fixed $n$. Indeed the
tail outside a finite $J\subset I$ is bounded by $\mu_n(I\setminus J)$
independently of $g$, and this tends to zero as $J$ exhausts $I$.
Therefore
$H=\{g:\lim_n\mu_n(D_g)=0\}$ is Borel. Countably many translates
cover $G$, hence $H$ has positive Haar measure and thus finite
index. It is open. To see this directly, approximate $H$ in measure
within one third of its measure by a clopen union of cosets of an
open normal subgroup $U$. Such approximation follows by regularity
and the clopen basis. Every $u\in U$ preserves the approximation,
so $uH$ intersects $H$, which gives $U\subseteq H$.

Write $K=\Qbar^H$ and normalise Haar measure on $H$ to mass one.
Dominated convergence and summation of nonnegative terms give
\[
 0=\lim_n\int_H\mu_n(D_g)\,dg
   =\lim_n\sum_{v\in I}\mu_n(\{v\})\,\Pr_{g\in H}(gx_v\ne x_v).
\]
Each tuple with an entry outside $K$ has a stabiliser of index at
least two in $H$, hence contributes a probability at least $1/2$.
The total $\mu_n$-mass of such places tends to zero, as required.
\end{proof}

\begin{proof}[Proof of \cref{main}]
Apply \cref{generic} to all the $c_{v,r}$ and the countable set
of moduli of the entries of all $L$. Since $|q_v^{irt}|=1$, for
the resulting $\sigma$ all transcendental entries must occur in
rows belonging to its exceptional set. Thus the set $D_*$ of rows
with a transcendental entry lies in $\nuu$.

Replace rows on $D_*$ by zero. For any $\sigma$ there is a place
$v\notin D_*\cup D$ since this union belongs to a proper ideal.
At that place
\[
           q_v^{idt}=\sigma(c_{v,d})/L_{v,d}.
\]
The right side has only countably many possible values as $v,L$
and $\sigma$ vary, since the numerator belongs to a finite set
for each such $v$. For each fixed $v$, the map
$t\mapsto q_v^{idt}$ has countable fibres. Thus only countably many
$t$ can occur. The conjugates of the modified array consequently
have at most countably many classes modulo $\nuu$. Every automorphism
of the algebraic numbers extends to $\CC$ by a transcendence basis.
Apply \cref{compact} and adjoin $D_*$ to its exceptional set.
\end{proof}

For a fixed index set with no exceptions a shorter argument works
for the projective coefficients. When a scalar twist appears with
exponent $r$ on the $r$-th entry, $c_{v,r}^d/c_{v,d}^r$ drops the
twist. Each of these ratios then has countable orbit, hence is
algebraic. Indeed any transcendental complex number can be sent to
any other by extending the two singletons to transcendence bases and
then extending the induced field isomorphism to algebraic closures.
The orbit of the joint sequence is countable because each matching member of
the family determines a single sequence of ratios.
\Cref{compact} applies directly. For a cofinite comparison and
already algebraic projective ratios, the same argument applies
modulo finite changes.

\section{A countable family of joint spherical spectra}\label{sec:hecke}
Write $\Adele_F$ for the adele ring of $F$, put
$G=\GL_d(\Adele_F)$, and write $F_v$ for a completion at a finite
place, with integers $\mathcal O_v$ and uniformiser $\varpi_v$.
Our compact subgroup $K_v=\GL_d(\mathcal O_v)$ is inserted into
the single factor at $v$. In a unitary representation $\pi$, on
the subspace of $K_v$-fixed vectors set
\[
 h_{v,r}=\operatorname{diag}(\varpi_v I_r,I_{d-r}),\qquad
 T_{v,r}x=\sum_{gK_v\subset K_v h_{v,r}K_v}\pi(g)x
 \quad(1\le r\le d).
\]
Each coset is counted once. Right multiplication of its representative
by $K_v$ fixes the summand, and left multiplication permutes the
cosets, so the result is again $K_v$-fixed. For $r=d$ there is one
coset, acting by an invertible operator.

\begin{lemma}\label{heckecount}
Let $\HH$ be a separable Hilbert space with a unitary $G$-action.
Consider closed irreducible subrepresentations with continuous orbit
maps. For each one, at each finite place where there exists a common
nonzero $K_v$-fixed eigenvector for the $T_{v,r}$, record its
eigenvalues $(\lambda_{v,r})_{1\le r\le d}$. At the other places
record zero rows. The resulting arrays are well defined and form
an at most countable set. Different places may use different vectors.
\end{lemma}
\begin{proof}
On one such representation $U$ let $P$ be the average over $K_v$,
the orthogonal projection to $U^{K_v}$. For $h\in\GL_d(F_v)$
the compression $P\pi(h)P$ is integration against the bi-invariant
probability measure on its double coset. This probability measure
is unique by transitivity of the two compact group actions.
Transposition preserves each double coset by elementary divisors and
hence its probability measure. It reverses convolution. A convolution
of two such measures is again bi-invariant and supported on finitely
many double cosets by compactness of the product and openness of
$K_v$ locally. It is therefore fixed by transposition. Thus the
compressions commute. On the fixed space $T_{v,r}$ is the compression
for $h_{v,r}$ multiplied by its number of right $K_v$-orbits, since
these cosets have equal mass and the integrand is constant on each.

Every $g\in G$ is a product of a local element and an element
commuting with that entire local group. The second commutes with $P$,
so $P\pi(g)P$ on the fixed space commutes with every $T_{v,r}$.
For a common eigenvector $x\ne0$, irreducibility makes the span of
$\pi(g)x$ dense in $U$ and the span of $P\pi(g)x$ dense in the
fixed space. Each eigenvalue thus holds on that whole space by
boundedness. This proves uniqueness of the row.

For two nonorthogonal subrepresentations, projection of one onto
the other is a nonzero intertwiner, since the group action is
unitary. Its kernel is closed and invariant, hence zero. Interchanging
the roles gives the same in the other direction. Consequently the
sets of places admitting the required eigenvectors coincide and all
their recorded rows agree. Representatives for distinct arrays thus
give pairwise orthogonal nonzero subspaces in a separable space.
\end{proof}

\begin{proposition}\label{spectral}
Let $(c_{v,r})$ be as in \cref{main}, indexed by a countably infinite
set of finite places of $F$. Suppose that for each $\sigma$ one can
choose a subrepresentation as in \cref{heckecount} in the same
$\HH$, an integer $a$ and a real $t$ so that outside some set
in $\nuu$ there are joint eigenvectors at $v$ with
\begin{equation}\label{eq:twist}
 \lambda_{v,r}
   =q_v^{-irt}\,q_v^{r(d-r)/2}\,q_v^{-ar/2}\,\sigma(c_{v,r}).
\end{equation}
Then the conclusion of \cref{main} holds.
\end{proposition}
\begin{proof}
For every recorded array and $a\in\ZZ$ take
$L_{v,r}=q_v^{ar/2-r(d-r)/2}\lambda_{v,r}$.
This countable family satisfies \eqref{eq:match}.
\end{proof}

The fixed-space argument has a specific role. Knowing merely that
each place gives countably many possible entries would not imply
countability of the joint arrays. For example the algebraic sequence
$(\sqrt p)_p$ has two possible conjugates at each prime and generates
an infinite extension, since finite sets of primes are independent
in $\QQ^\times/\QQ^{\times2}$ by their valuations.

\section{From the external statement to the spectral hypothesis}\label{sec:bridge}
All line numbers in this section, except those explicitly identified
as solution lines, refer to the challenge file at the revision in
\ATCref. We spell out the uses of existence data to ensure that a
change of comparison does not change the ambient Hilbert space.

\subsection{Quantifiers and localisations}
In lines 1168--1175 the coefficient prime, called $p$ there, is
$\ell$ here. After choosing closures, a standard period datum and
the number field $F$, one obtains a world $w$, elements $\phi_v$ of
degree one and completions $C$. For dimension $d>0$ one obtains an
atlas $A$ and cusps $B$ satisfying the stated soundness conditions.
These witnesses are common to every comparison, including the
measure used in the construction of the ambient space.
Only then is the isomorphism $\iota:\Qlbar\to\CC$ universally
quantified. Existence of at least one such field isomorphism is
already asserted in line 1170. The choices of closures in lines
541--565 identify with ordinary algebraic closures, with the unique
extensions of absolute values at complete nonarchimedean places.

Finite places in lines 16--34 and 291--299 are nonzero primes of
the ring of integers, with absolute norm $q_v$ and the usual residue
characteristic. The local fields in \texttt{Site} (lines 591--605)
are complete with dense image of $F$ by lines 926--938.
Algebraic integers have norm at most one by their monic equations
and the ultrametric inequality. The centre condition specifies
the prime ideal and hence the valuation up to positive scale.
The specified norm of the residue characteristic fixes the scale.
Indeed, units of the localised integer ring have norm one, and
the norm of a uniformiser is fixed by the ramification index.
Thus the local field is $F_v$. The embedding of algebraic closures
and equivariance identify the Galois homomorphism with restriction
along that embedding, up to the usual conjugacy of choices.

The degree is additive and the image of the degree-zero part is
exactly inertia by the residue criterion in lines 935--936. The
displayed lift of degree one acts on residues by $x\mapsto x^{q_v}$.
Every other element of degree one differs by one of degree zero.
Indeed the action of the $j$-th power of arithmetic Frobenius
to the algebraic residue field determines the integer $j$, since
its reductions detect $j$ modulo every positive integer.
The inverse in line 1103 therefore gives geometric Frobenius in
an unramified representation. In particular, restriction to the
degree-zero part tests ordinary unramifiedness.

\subsection{The period field and its action}
The term \texttt{Standard} in lines 754--755 supplies a recipe.
We use its de Rham clauses only. We recall the ordinary construction
of the period field in the form of \cite[Definition 6.1]{Scholze}
over the completed algebraic closure $\CC_\ell$ of $\Ql$.
The recipe's complete field is $\CC_\ell$ by the dense isometry
in lines 668--670. Its ring $T$ is identified by lines 672--678
with $\mathcal O_{\CC_\ell}^{\flat}$. The sequences are precisely
the coherent $\ell$-power roots with integral zeroth term. The given
multiplication and limiting addition are the operations on the tilt.
Hence the ring called $Q$ in lines 637--640 is
$A_{\rm inf}[1/\ell]$ with $A_{\rm inf}=W(T)$.

Let $D$ and $w_D:Q\to D$ denote the ring and map called $D,w$ in
the recipe. The composite of $A_{\rm inf}\to D$ with $\theta:D\to
\CC_\ell$ is Fontaine's map. Indeed line 685 puts the image of
$A_{\rm inf}$ in the unit ball, so the map is $\ell$-adically
continuous. Its prescribed action on Teichm\"uller elements in
line 684 determines it on Witt expansions, since $T$ is perfect.
Its kernel is $(\xi)$ by line 686. The scalar map from $\Zl$ in
lines 687--688 is canonical. Two unital ring maps from $\Zl$ into
$A_{\rm inf}$ agree modulo every $\ell^m$ by integer approximation,
and this Witt ring is $\ell$-adically separated.

Writing $t_D$ for the recipe parameter, lines 689--691 show that
$w_D$ induces compatible isomorphisms
\[
         Q/(\xi^m)\ \simeq\ D/(t_D^m),\qquad m\ge1 .
\]
Injectivity follows from the divisibility equivalence and
surjectivity from approximation. By lines 693--696 every compatible
system on the right comes from exactly one element of $D$, by choosing
representatives in $D$ and applying completeness. Thus $D$ identifies
as a $\Ql$-algebra with $B_{\ddd}^+$. The embedding and fraction
conditions of lines 699--703 identify the field of the datum with
$B_{\ddd}$. The given Galois action preserves $D$ in both directions
by line 706, applied also to inverse group elements. It preserves
the unique maximal ideal and hence is continuous for its powers.
Lines 707--710 prescribe the action on $A_{\rm inf}$ by the tilt of
the continuous extension of the action on $\Qlbar$. Inverting $\ell$
and using density in the ideal-adic completion determines the action
on $D$, hence on its fraction field. This identifies the action
without requiring any continuity assertion about the abstract
comparison isomorphism $\iota$.

\subsection{The scalar extension in the de Rham test}
Fix an embedding $E\hookrightarrow\Qlbar$ over $\Ql$ and set
$X=\Qlbar\otimes_E V$. Absolute irreducibility gives
\texttt{FRep.Simple}. Matrix entries are continuous after extension
by the isometry on $E$ and the finite linear combinations defining
the coefficient functions of lines 339--341. The inertia criterion
above gives \texttt{World.FinitelyRamified}.

At $v\mid\ell$, lines 911--914 and 971--975 give a lift as in
lines 794--801. Its embedding of $F_v$ in $\Qlbar$ is isometric,
so it agrees on $\Ql$ with the base embedding by density of the
rationals. Its conjugacy identity identifies the local group with
the corresponding subgroup of $G_{\Ql}$ by extension of the
embedding to the algebraic closures. This agrees with the ordinary
period action up to a change of embedding. By lines 860--861 it
remains to check the spanning assertion of lines 810--816.

In those lines, with the scalar conventions of lines 765--784,
the tensor product is $X\otimes_{\Ql}B_{\ddd}$ with $\Qlbar$
acting on the first factor. Let $V_0$ be the underlying
$\Ql$-representation of $V$. The map
\[
 V_0\otimes_{\Ql}B_{\ddd}\ \longrightarrow\ X\otimes_{\Ql}B_{\ddd},
 \qquad y\otimes b\longmapsto (1\otimes y)\otimes b
\]
commutes with the local actions. Its image spans the target over
$\Qlbar$ because $1\otimes V_0$ spans $X$. The ordinary de Rham
property supplies an invariant $B_{\ddd}$-basis on the left.
Its images are fixed vectors on the right. The $\Qlbar$-span of
their $B_{\ddd}$-multiples is the entire target, precisely the
required assertion. This uses the full underlying rational vector
space, so it accommodates a finite coefficient extension.
Together these verifications give \texttt{IrreducibleGeometric} in
lines 1098--1099.

\subsection{One separable ambient representation}
The completions of lines 366--376 are the ordinary completions of
$F$ by density, completeness and the given absolute values. Replacing
a nonarchimedean absolute value by a positive power preserves its
integers and topology. The restricted product in lines 387--396 is
therefore the adele ring. It is second countable by the countably
many open products cut out by integrality off a finite set. The
group $G$ inherits second countability by the map consisting of a
matrix and its inverse. Its quotient by the closed subgroup in lines
507--509 is second countable, since the quotient map is open.

Lines 510--513 give a finite invariant Borel measure on this quotient.
Its complex $L^2$ is a separable Hilbert space $\HH$. Indeed a
countable basis generates a countable Boolean algebra of sets,
and by the monotone class theorem every Borel set is approximable
in measure by this algebra. Approximation by step
functions with rational real and imaginary parts now gives
separability. Translation acts unitarily.

For each $\iota$, the existence part of \texttt{Correspondence.forward}
in lines 1144--1145 gives a cusp and an integer $a$ satisfying
\texttt{Match}. By lines 1053--1056 and 431--437 a twist of its
representation by the $it$-th power of the norm for some real $t$
embeds linearly and isometrically in $\HH$. The almost-everywhere
equalities there are equalities in $L^2$ for each group element and
vector. The image is closed by completeness and irreducible by
lines 74--105, since multiplying operators by nonzero scalars
preserves stable subspaces. Its orbit maps are continuous since
the original orbit maps are continuous and the norm is a continuous
character. For the latter assertion use the finite product of local
norms in lines 467--468 and 489--491 near each element, as the
integral invertible matrices outside finitely many places have
local norm one. Integrality here is imposed on both matrix and
inverse. By lines 481--483 and 492--496 each $h_{v,r}$ inserted
in the single factor has norm $q_v^{-r}$.

\subsection{Cosets, scalars and the field}
The local component of lines 439--445 embeds equivariantly into
the cusp before the twist. At a matched place the conditions of
lines 446--460 supply a nonzero fixed vector. Its image remains
fixed after twisting since the norm is one on $K_v$. The cells in
lines 46--65 index exactly the cosets used for $T_{v,r}$. Indeed
column lattices determine cosets $gK_v$, and the lattices in the
double coset contain $\varpi_v\mathcal O_v^d$ with quotient of
dimension $d-r$ modulo this latter lattice. Conversely each such
residue subspace gives a lattice in the double coset by lifting a
basis adapted to the subspace. Lines 497--498 enforce that every
chosen representative has exactly the required column lattice, so
the fallback case of the definition causes no ambiguity.

The roots in lines 1102--1108 are the geometric Frobenius eigenvalues
transported by $\iota$ and multiplied by $q_v^{-a/2}$. Taking the
$r$-th elementary symmetric function contributes $q_v^{-ar/2}$.
The Hecke formula contributes $q_v^{r(d-r)/2}$ and the spectral
twist $q_v^{-irt}$. Consequently
\[
 \lambda_{v,r}=q_v^{-irt}q_v^{r(d-r)/2}q_v^{-ar/2}\iota(c_{v,r}).
\]
In particular
\[
 \frac{\lambda_{v,1}^d}{q_v^{d(d-1)/2}\lambda_{v,d}}
                     =\iota(z_v(V)).
\]
Thus even the first and last operators suffice for the projective
trace when that sequence is already algebraic.

\begin{proof}[Proof of \cref{field}]
Fix a single $\iota_0$ and use the array $\iota_0(c_{v,r})$.
As $\iota$ runs over $\sigma\iota_0$ for $\sigma\in\aut(\CC/\QQ)$,
the last calculation is \eqref{eq:twist}. The cofinite clause
\texttt{Match} gives a cofinite comparison. Apply \cref{spectral}
with point masses along an enumeration of the good places to get
the assertion with finitely many omissions. When the omitted
coefficients are algebraic we can adjoin them to the resulting
field. To remove omissions without an algebraicity assumption,
use \texttt{Correspondence.good} in lines 1151--1152. For each
$\iota$ the cusp chosen for that comparison matches on the same
set of all good places. Use $\nuu=\{\varnothing\}$ in \cref{spectral}.
Pulling the generated field back through $\iota_0$ proves the
assertion inside $E$.
\end{proof}

\section{Projective traces and the cofinite orbit argument}
For clarity we isolate the version needed for geometric constituents
of a rational compatible system. A weaker reciprocity input is sufficient.

\begin{corollary}[Projective traces over the rationals]\label{old}
Take $F=\QQ$, $E=\Ql$ in \cref{field}. Suppose the quantities
$z_p(V)$ are algebraic over $\QQ$ for cofinitely many good $p$.
Using only the existence of a spectral match away from finitely many
places for each comparison, all the algebraic values $z_p(V)$
belong to a single number field in $\Ql$.
\end{corollary}
\begin{proof}
Fix one comparison and retain just the algebraic entries, in order
of increasing $p$. Each automorphism of $\Qbar$ extends to $\CC$.
By the Hecke calculation its sequence of conjugates agrees on a tail
with a member of a countable list, since the quotient
$\lambda_{p,1}^d/(p^{d(d-1)/2}\lambda_{p,d})$ cancels the twist.
Apply the next lemma to the coordinate maps on $\Gal(\Qbar/\QQ)$,
using the list index together with the start of the tail to index
the covering sets. The finite orbit has a closed stabiliser of finite
index, hence an open stabiliser. Its fixed field contains every
retained entry. Pull the generated subfield back by the comparison.
\end{proof}

\begin{lemma}[A tail version of descent]\label{patch}
Let $G$ be a profinite group and $z_n:G\to K$ locally constant
maps, $n\ge0$, to a set. Assume $z_n(x)=z_n(y)$ implies
$z_n(ax)=z_n(ay)$ for all $a\in G$. Suppose $G$ is covered by
countably many sets $P_i$ and that on each $P_i$ the maps $z_n$
are constant for $n\ge m_i$. The map $x\mapsto(z_n(x))_n$ has finite image.
\end{lemma}
\begin{proof}
If no nonempty clopen set has a constant tail, start with $U_0=G$.
Given $U_i$, skip an empty $P_i$ by setting $U_{i+1}=U_i$.
Otherwise take $x\in P_i$. Some $y\in U_i$ differs from $x$ at
some coordinate $n\ge m_i$. Take a nonempty clopen neighbourhood
$U_{i+1}\subset U_i$ of $y$ on which this coordinate is constant.
It misses $P_i$. Compactness gives a point in all $U_i$, contradicting
the cover. Thus there is a nonempty clopen set with a constant tail.
Finitely many left translates cover $G$ and each has a constant tail
from the same index. Each earlier coordinate has finite image by
compactness, proving the claim.
\end{proof}

The companion source \file{Orbit.lean} proves the two steps
\texttt{patchTail} and \texttt{finiteOrbit} with the topological
properties stated as explicit hypotheses. Nonempty basis patches
admit intersections of descending sequences, each patch has
finitely many translates covering the group, and finite prefixes
have finite image. These properties hold for the clopen cosets
used above. The file was checked with Lean 4.34.1 and its standard
library. The formalisation covers this inference only. The choice
of spectra, the interpretation of arithmetic objects and the
density-zero argument are separate mathematical steps.

\section{Code and reproducibility}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883674}{10.5281/zenodo.25883674}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The local comparison script \file{compare_atc.py} checks the archived
statements against each other. The separate \file{Orbit.lean} file
checks a finite lemma, independently of the external project.
The challenge in \ATCref\ specifies the conclusion. Its last
placeholder is filled in the separate solution module. There
the statement in lines 501--508 has the same quantifier order.
Lines 509--522 construct the witnesses and use a final universal
comparison. In the solution, lines 463--484 build the forward
and good clauses, the latter using the auxiliary result in
lines 354--370. These observations locate the dependencies.
The independent checks in \cite{Verify} apply to the imported
formal theorem. We have not rerun its full dependency graph.
Neither comparison with formal definitions nor an external
kernel check makes the deductions above a formal proof.

\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with the mathematical development,
drafting, source comparison and review. The deductions are presented
for mathematical verification.

\end{document}